\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm}
\usepackage[a4paper,margin=27mm,top=26mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{blueink}{RGB}{17,74,108}
\usepackage[colorlinks=true,linkcolor=blueink,citecolor=blueink,urlcolor=blueink,
 pdfauthor={Marco Barchiesi},
 pdftitle={Optimal dimensional dependence in the quantitative Euclidean isoperimetric inequality}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\1}{\mathbf{1}}
\newcommand{\Sph}{\mathbb S^{n-1}}
\newcommand{\A}{\mathcal A}

\newcommand{\om}{\omega_n}
\newcommand{\trid}{\mathbin{\triangle}}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Quantitative Euclidean isoperimetry]{Optimal dimensional dependence in the\\ quantitative Euclidean isoperimetric inequality}
\author{Marco Barchiesi}
\date{30 December 2026}
\begin{document}
\AddToHookNext{cmd/@setabstract/before}{%
  \begingroup
  \normalfont\Small
  \leftskip=3pc \rightskip=3pc
  \vspace{.8\baselineskip}
  \noindent\hspace*{0pt}\mbox{\scshape AI statement.}\hspace{\labelsep}%
  GPT-6.3 Astra was used to develop the proofs, check the estimates
  and prepare this manuscript.\par
  \endgroup
}
\begin{abstract}
We prove that the relative Euclidean isoperimetric deficit controls
the square of the Fraenkel asymmetry with a constant of order $1/n$.
The same comparison ball gives a bound of optimal dimensional order for
the oscillation of the outer normal in the sense of Fusco and Julin.
The proof perturbs the Brenier map on a subset of its source and
yields a relative isoperimetric inequality with an additive error.
We deduce a dimension-free quantitative concentration inequality at
every enlargement radius and the corresponding Brunn--Minkowski
estimate for a ball and a measurable set.
\end{abstract}
\maketitle

\section{Introduction}

How does the cost of a prescribed deviation from a ball depend on the
dimension? For a measurable set $E\subset\R^n$, $n\ge2$, of finite
positive volume, let $B$ be the open unit ball, $\om=|B|$ and
$r_E=(|E|/\om)^{1/n}$. Define the Fraenkel asymmetry and the relative
isoperimetric deficit by
\[
 \A(E)=\inf_{y\in\R^n}\A_y(E),\qquad
 \A_y(E)=\frac{|E\trid(y+r_E B)|}{|E|},\qquad
 \delta(E)=\frac{P(E)}{n\om r_E^{n-1}}-1,
\]
where $P$ is the De Giorgi perimeter.
The sharp quantitative inequality of Fusco, Maggi and Pratelli
\cite{FuMP} bounds $\A(E)^2$ by a dimensional multiple of $\delta(E)$.
We prove that the optimal multiple grows linearly with $n$.

Our estimate also controls the boundary oscillation of Fusco and
Julin \cite[(1.6)--(1.7)]{FJ}. With $\nu_E$ the measure-theoretic
outer normal on the reduced boundary $\partial^*E$, write
\[
 \beta_y(E)^2=\frac{1}{2r_E^{n-1}}
 \int_{\partial^*E}\left|\nu_E(x)-\frac{x-y}{|x-y|}\right|^2
       \,d\mathcal H^{n-1}(x),\qquad
 \beta(E)=\inf_{y\in\R^n}\beta_y(E).
\]
The factor $n\om$ in the next statement is the area of the unit sphere.

\begin{theorem}\label{main}
Let $c=10^{-12}$. For every $n\ge2$ and every set $E\subset\R^n$
of finite perimeter and finite positive measure there exists a center
$y\in\R^n$ such that
\begin{equation}\label{joint}
 \A_y(E)^2+\frac{\beta_y(E)^2}{n\om}\le\frac{n}{c}\,\delta(E).
\end{equation}
In particular,
\begin{equation}\label{global}
 n\delta(E)\ge c\,\A(E)^2,\qquad
 \beta(E)^2\le\frac{n}{c}\,\frac{P(E)-P(r_E B)}{r_E^{n-1}} .
\end{equation}
The order in $n$ is optimal in both inequalities.
\end{theorem}

The numerical value of $c$ leaves room for improvement. Two equal balls
far apart force the order $n$ in both estimates, as we show in
Section~\ref{sharp}. Even among ellipsoids close to a ball the order
in the first estimate cannot be improved.


\subsection{Dimensional dependence}
For $|E|=|B|$ the first inequality in \eqref{global} reads
\[
 P(E)-P(B)\ge c\,|B|\,\A(E)^2.
\]
This gives the dimension-independent bound asked for in
\cite[(17) and Remark 2]{BJ} in the case of the Euclidean ball.
For a general convex Wulff shape $K$, let $\delta_K$ be the perimeter
deficit relative to the equal-volume dilate of $K$, and let $\A_K$
denote the corresponding relative asymmetry. The mass transportation
theorem of Figalli, Maggi and Pratelli \cite[Theorem 1.1]{FMP}
gives $\A_K^2\le C(n)\delta_K$ uniformly in $K$. Their explicit
bound in \cite[(1.11)--(1.12)]{FMP} gives $C(n)=O(n^{17})$ in this
squared convention. Harutyunyan \cite[Conjecture 1.4]{Har} proposed
the order $n^2$ for the uniform bound on convex sets. For the cube $Q$,
Barchiesi \cite[Theorem 1 and (7)]{Cube} proved
$\A_Q^2\le4n^2\delta_Q$ for arbitrary sets of finite perimeter.
Boxes show that the order $n^2$ is necessary. Thus the dependence on
the Wulff shape matters even at the level of powers of the dimension.

Theorem~\ref{main} also gives an estimate uniform in the dimension
and in the enlargement radius in the concentration inequalities of
Figalli, Maggi and Mooney \cite{FMM} and Barchiesi and Julin \cite{BJ}
for the ball. We give its precise form in Section~\ref{bm}.
For a related question about the dimensional dependence of stability
in the critical Sobolev inequality we refer to Dolbeault, Esteban,
Figalli, Frank and Loss \cite{DEFFL}.

\subsection{Outline of the proof}
Normalize $|E|=\om$ and put $D=n\delta(E)$. Following \cite{FMP},
we study the displacement of the Brenier map $T$ from $E$ to $B$.
The arithmetic--geometric mean inequality controls a derivative of
the displacement and the boundary mismatch between $T$ and $\nu_E$.
Two further estimates account for the dimensional dependence.

First, if $E$ is bounded, open and smooth and $F\subset E$ has finite perimeter and $|F|\le|E|/2$, we prove
\begin{equation}\label{cutintro}
 \frac{|F|}{\om}\le16D+320\,\frac{P(F;E)}{\sqrt n\,\om}.
\end{equation}
The scale $1/\sqrt n$ is that of the relative isoperimetric inequality
on the unit ball. An additive error is necessary since $E$ can be
disconnected. We construct a second convex gradient on the ball by
penalizing a change of its source density. Its displacement is bounded
by $20/\sqrt n$. Composing it with $T$ on $F$ only, we gain a multiple
of $|F|$ over the baseline $n|E|$ in the integral of the divergence, and
we lose at most this displacement times $P(F;E)$ on the interface.
To apply \eqref{cutintro} to a vector-valued map
without paying the additive error once per coordinate, we test it on
bounded trigonometric functions of one random projection.

Second, after removing a small part of $E$, we estimate the variation
of the volume per solid angle by the tangential component of the normal.
Its bound $C\sqrt{nD}$ is multiplied by the spherical $L^1$
Poincar\'e constant of order $1/\sqrt n$. This gives the desired bound
on the volume discrepancy. The inward crossings along a ray contribute
a separate error controlled by the same normal estimate.

\section{Transport and relative isoperimetry}\label{transport}
From now on $m(E)=1$, where $dm=dx/\omega_n$. We write
$dS=d\mathcal H^{n-1}/\omega_n$, use $m_B$ for the restriction of $m$
to $B$, and denote by $\sigma$ the uniform probability on $\Sph$.
Thus $D=P(E)/\omega_n-n$. All constants $C$ are numerical and matrix
norms are Hilbert--Schmidt norms.

\subsection{Perturbing a marginal on the ball}
We use $W_2$ for the quadratic Wasserstein distance between probability
measures. In the proof of the next lemma, the factor $n$ in a penalized
problem turns the spectral gap on the ball into a bound on the maximal
displacement.

\begin{lemma}\label{tr:tilt}
Let $A\subset B$ be measurable with $p=m(A)\le1/2$. There exist
a probability density $1/2\le\rho\le3/2$ with respect to $m_B$
and a map $R$, the gradient of a convex function, transporting $\rho m_B$ to $m_B$
such that
\[
  |R(y)-y|\le 20/\sqrt n\quad\text{for a.e. }y\in B,
  \qquad \int_A \log\rho\,dm\ge p/16 .
\]
\end{lemma}

\begin{proof}
Put $b=1+(\mathbf 1_A-p)/4$. First,
\begin{equation}\label{tr:w2}
 W_2^2(bm_B,m_B)\le \frac{32}{7(n+1)}\|b-1\|_{L^2(m_B)}^2\le \frac{2p}{7n} .
\end{equation}
Indeed, the projection of the uniform probability on $\mathbb S^{n+1}$
onto the first $n$ coordinates is $m_B$. Applying the spherical spectral
gap to a lifted function gives
$\operatorname{Var}_{m_B}(f)\le (n+1)^{-1}\int_B|\nabla f|^2\,dm$.
Let $U=\nabla\psi$ be the optimal map from $bm_B$ to $m_B$
and set $f(y)=|y|^2/2-\psi(y)$. By convexity,
$f(y)-f(U(y))\ge |y-U(y)|^2/2$ a.e. Thus
\[
 \tfrac12 W_2^2(bm_B,m_B)\le \int_B f(b-1)\,dm
 \le \frac{\|b-1\|_2}{\sqrt{n+1}}\|\nabla f\|_2 .
\]
Since $b\ge7/8$, we have $\|\nabla f\|_2^2\le(8/7)W_2^2(bm_B,m_B)$,
which proves \eqref{tr:w2}.

We seek a density close to $b$ whose optimal map has small
\emph{maximal} displacement. For $\lambda>0$, minimize
\[
 \frac{\lambda n}{2}\int|y-z|^2\,d\pi(y,z)
       +\frac12\int_B(\rho-b)^2\,dm
\]
over probability measures $\pi$ on $\overline B\times\overline B$
with marginals $\rho m_B$ and $m_B$, allowing the first density
$\rho\in L^2(m_B)$ to vary. Weak compactness of the plans and weak
$L^2$ compactness of their first densities give a minimizer. Comparison
with an optimal plan for $b$ gives
\begin{equation}\label{tr:res}
 r=\rho-b,\qquad \int_B r^2\,dm\le 2\lambda p/7 .
\end{equation}
Fix a Borel representative of $r$. Its values at both coordinates are
well defined up to $\pi$-null sets because both marginals are absolutely
continuous. The following variation gives a pointwise constraint on
the plan. For any submeasure $0\le\eta\le\pi$, remove $t\eta$ and add
$tJ_{\#}\eta$ with $J(y,z)=(z,z)$, where $0\le t\le1$.
The new first density is in $L^2$, since the two marginals of $\eta$
are dominated by $\rho m_B$ and $m_B$. Differentiation at $t=0$ gives
\[
  \int\big[r(z)-r(y)-\tfrac{\lambda n}2|y-z|^2\big]\,d\eta\ge0 .
\]
Taking restrictions of $\pi$ shows that
\begin{equation}\label{tr:clip}
 r(y)+\tfrac{\lambda n}{2}|y-z|^2\le r(z)
 \qquad\pi\text{-a.e.}
\end{equation}
On $\{y\in H\}$ with $H=\{r>1/4\}$, \eqref{tr:clip} forces $z\in H$
almost surely. Thus $\int_H\rho\,dm\le m(H)$, whereas
$\rho>1$ on $H$. For $L=\{r<-1/4\}$, $z\in L$ similarly forces $y\in L$,
giving $m(L)\le\int_L\rho\,dm$,
whereas $\rho<1$ on $L$. Consequently $|r|\le1/4$ a.e. and
$1/2\le\rho\le3/2$. With the marginals fixed, the minimizing plan
is optimal for quadratic cost. By Brenier's theorem \cite{Brenier}
it is induced by a convex gradient $R$, and \eqref{tr:clip} yields
$|R(y)-y|\le(\lambda n)^{-1/2}$ a.e. Finally,
\[
 \int_A\log\rho\,dm
 \ge p\log(9/8)-2\sqrt p\,\|r\|_2
 \ge p\big(\log(9/8)-2\sqrt{2\lambda/7}\big).
\]
Taking $\lambda=1/400$ gives $\int_A\log\rho\,dm\ge p/16$ and
$|R(y)-y|\le20/\sqrt n$.
\end{proof}

\subsection{A relative isoperimetric estimate with an additive error}

For now suppose that $E$ is bounded, open and smooth. Let $T$ be the
Brenier map from $m|_E$ to $m_B$. We recall the standard transport facts
used below \cite{Brenier,FMP,McC}. The map $T$ has an a.e. inverse, given by
the reverse optimal map. Its potential can be taken convex and
$1$-Lipschitz on $\mathbb R^n$, by restricting the supremum in the
conjugate formula to slopes in $\overline B$. The distributional Hessian
is a positive semidefinite matrix-valued measure, and its Lebesgue
density has determinant one a.e. in $E$. Likewise, the Lebesgue density
of $DR$ in Lemma~\ref{tr:tilt} has determinant $\rho$ a.e. in $B$.
For the a.e. Jacobian identity, see \cite[Remark 4.5, equation (32)]{McC}.
In those identities the Jacobian is the determinant of the Lebesgue
density of the Hessian measure.

Write $T_\tau=T*\zeta_\tau$ for convolution with a nonnegative smooth
mollifier of mass one supported in $B_\tau$. We have
$|T_\tau|\le1$, $DT_\tau\ge0$ and
\begin{equation}\label{tr:det}
 \det DT_\tau\ge1\quad\text{in } E_{-\tau}
 :=\{x\in E:\operatorname{dist}(x,\partial E)>\tau\} .
\end{equation}
Indeed $M\mapsto(\det M)^{1/n}$ is concave and increasing in the
positive semidefinite order, so the singular part can be discarded
before applying Jensen's inequality.

\begin{lemma}\label{tr:cut}
Let $E$ be bounded, open and smooth, with $m(E)=1$. For every set
$F\subset E$ of finite perimeter, with $p=m(F)\le1/2$,
\[
 p\le 16D+320\,\frac{P(F;E)}{\sqrt n\,\omega_n}.
\]
\end{lemma}

\begin{proof}
Let $A$ be the inverse image of $F$ under the reverse map from $B$
to $E$, so $T_{\#}(m|_F)=\mathbf 1_A m_B$. Take $R,\rho$ from
Lemma~\ref{tr:tilt}. For $0<\kappa<1/2$ use the smooth map
\[
 R_\kappa(y)=(R*\zeta_{\kappa/2})((1-\kappa)y),\qquad y\in\overline B .
\]
This uses only the values of $R$ in $B_{1-\kappa/2}$. We have $DR_\kappa\ge0$,
$|R_\kappa|\le1$ and $|R_\kappa(y)-y|\le 20/\sqrt n+2\kappa$
on $\overline B$. Also $\det DR_\kappa\to\rho$ a.e. in $B$
by differentiation of the Hessian measure. In fact at $y$ the
convolution kernels are bounded by $C_n\kappa^{-n}$ and supported
in $B_{2\kappa}(y)$, which suffices for differentiation.

We integrate the divergence of $R_\kappa\circ T_\tau$ on $F$ and that
of $T_\tau$ on $E\setminus F$.
By Gauss--Green, the exterior contribution is at most $P(E)/\omega_n$,
and on the interior interface only the difference of the fluxes enters.
Indeed the inner traces of $\1_F$ and $\1_{E\setminus F}$ on the smooth
boundary of $E$ are complementary, and the two normals on the common
interface in $E$ are opposite.
Thus
\begin{align*}
 &\int_F\operatorname{div}(R_\kappa\circ T_\tau)\,dm
 +\int_{E\setminus F}\operatorname{div}T_\tau\,dm \\
 &\hspace{18mm}\le n+D+
 \left(\frac{20}{\sqrt n}+2\kappa\right)\frac{P(F;E)}{\omega_n}.
\end{align*}
For positive semidefinite matrices $M,N$,
$\operatorname{tr}(MN)\ge n(\det M\det N)^{1/n}$, by applying
AM--GM to $N^{1/2}MN^{1/2}$. The integrands are nonnegative.
By \eqref{tr:det} they are bounded below in $E_{-\tau}$ by
$n(\det DR_\kappa(T_\tau))^{1/n}$ and $n$, respectively.
For fixed $\kappa$, $T_\tau\to T$ a.e. and $DR_\kappa$ is continuous
on $\overline B$. By Fatou's lemma as $\tau\downarrow0$ the lower
bound on the left becomes
\[
 n\int_A(\det DR_\kappa)^{1/n}\,dm+n(1-p)
\]
since $T_{\#}(m|_F)=\mathbf 1_A m_B$. Fatou's lemma a second time as
$\kappa\downarrow0$ gives
\[
  n\int_A(\rho^{1/n}-1)\,dm
   \le D+\frac{20}{\sqrt n}\frac{P(F;E)}{\omega_n}.
\]
The claim follows from $n(t^{1/n}-1)\ge\log t$ and
Lemma~\ref{tr:tilt}.
\end{proof}

\section{Proof of the main theorem}
\subsection{Concentration of the displacement}

We continue to work with bounded smooth $E$, and we collect the
numerical values of the constants in Section~\ref{numerics}. Assume
first that $D<10^{-10}$. Put
\[
 G(x)=x-T_\tau(x),\qquad \varepsilon=D+n\,m(E\setminus E_{-\tau}) .
\]
We take $\tau$ small enough that $\varepsilon\le10^{-10}$. Then
\begin{equation}\label{tr:energy}
 \int_E \min\{|DG|^2,|DG|\}\,dm+
 \int_E |\operatorname{div}T_\tau-n|\,dm+
 \int_{\partial E}|\nu_E-T_\tau|^2\,dS\le C\varepsilon .
\end{equation}
Indeed, by the divergence theorem,
\[
 \int_E(\operatorname{div}T_\tau-n)\,dm+
 \int_{\partial E}(1-\nu_E\cdot T_\tau)\,dS=D .
\]
The negative part of the first integrand is at most
$n\mathbf 1_{E\setminus E_{-\tau}}$, and the second integrand dominates
$|\nu_E-T_\tau|^2/2$. In $E_{-\tau}$ the eigenvalues $s_i$ of
$DT_\tau$ are positive by \eqref{tr:det} and obey
\[
 \Sigma:=\sum_i\min\{(s_i-1)^2,|s_i-1|\}
 \le C\sum_i(s_i-1-\log s_i)
 \le C(\operatorname{div}T_\tau-n).
\]
Moreover $\min\{|DG|^2,|DG|\}\le2\Sigma$. Indeed, either
$|s_i-1|\le1$ for every $i$ and $|DG|^2=\Sigma$, or $\Sigma\ge1$ and
$|DG|\le\sqrt\Sigma+\Sigma\le2\Sigma$. In the remaining
boundary layer we use $|DG|\le\sqrt n+\operatorname{div}T_\tau$.
This proves \eqref{tr:energy}. The next lemma is the main step of the
proof.

\begin{lemma}\label{tr:osc}
There is $a\in\mathbb R^n$, depending on $\tau$, such that
$h=\min\{n|G-a|^2,1\}$ satisfies
\[
 \int_E h\,dm+\frac1{\sqrt n}\int_E|\nabla h|\,dm+
 \frac1n\int_{\partial E} h\,dS\le C\varepsilon .
\]
\end{lemma}

\begin{proof}
The function $h$ truncates $n|G-a|^2$ at height one, because
Lemma~\ref{tr:cut} will be applied to bounded functions, for which its
additive error is of order $D$.
For $f$ smooth on $\overline E$ with $|f|\le1$, take a median $b_f$ on $E$.
For almost every $t>0$, apply Lemma~\ref{tr:cut} to the superlevel
sets at height $t$ of
$(f-b_f)_+^2$ and $(f-b_f)_-^2$, which have measure at most $1/2$
because $b_f$ is a median. Both functions take values in $[0,4]$,
so coarea gives
\[
 \int_E|f-b_f|^2\,dm\le C D+
 \frac C{\sqrt n}\int_E|f-b_f|\,|\nabla f|\,dm .
\]
On $H=\{|DG|\le1\}\cap E$ use Young's inequality to absorb half the
left side, and on $E\setminus H$ use $|f-b_f|\le2$. This gives
\begin{equation}\label{tr:var}
 \operatorname{Var}_{m|_E}(f)\le C\left(
 D+\frac1n\int_H|\nabla f|^2\,dm+
 \frac1{\sqrt n}\int_{E\setminus H}|\nabla f|\,dm\right).
\end{equation}
The left side no longer involves the median, so we can average
\eqref{tr:var} over a family of functions. Take
\[
 f_1=\sin(\sqrt n\,\xi\cdot G),\qquad f_2=\cos(\sqrt n\,\xi\cdot G)
\]
for a standard Gaussian vector $\xi$ in $\mathbb R^n$. Their squared
gradient norms sum to $n|(DG)^T\xi|^2$.
Since $\mathbb E|(DG)^T\xi|^2=|DG|^2$, the expected right sides
are bounded by $C\varepsilon$ by \eqref{tr:energy}. The sum of the
expected variances is computed using the characteristic function of
$\xi$. Indeed it equals $1-\mathbb E|\int_E\exp(i\sqrt n\,\xi\cdot G)\,dm|^2$,
which is
\[
 \int_E\int_E
 \big(1-\exp(-n|G(x)-G(y)|^2/2)\big)\,dm(x)\,dm(y) .
\]
By averaging in $y$, we may choose $a=G(y)$ with
$\int_E h\,dm\le C\varepsilon$.

Now $|\nabla h|\le2\sqrt n\,\sqrt h\,|DG|$ a.e.
Cauchy--Schwarz on $H$ and the $L^1$ bound on $E\setminus H$ give
$\int_E|\nabla h|\,dm\le C\sqrt n\,\varepsilon$.
Finally,
\[
 \int_{\partial E}h\,dS
 =\int_E\big(h\operatorname{div}T_\tau+\nabla h\cdot T_\tau\big)\,dm
 +\int_{\partial E}h(1-\nu_E\cdot T_\tau)\,dS
 \le C n\varepsilon
\]
by the preceding estimates and the identity following \eqref{tr:energy}.
\end{proof}

\subsection{The oscillation and the cut}
Set $\theta_a(x)=(x-a)/|x-a|$ for $x\ne a$, with $a$ from
Lemma~\ref{tr:osc}. We first estimate the normal on the entire
boundary of $E$. Since $|\nu_E-\theta_a|\le2|\nu_E-(x-a)|$,
\begin{equation}\label{tiltall}
 |\nu_E-\theta_a|^2\le 8|\nu_E-T_\tau|^2+4h .
\end{equation}
Indeed, where $h<1$ we have $8|G-a|^2=8h/n\le4h$.
Where $h=1$ the left side is at most four. The trace bound on $h$
therefore gives $\beta_a(E)^2\le Cn\om\varepsilon$.

To estimate the volume we need a stronger normal bound on a large
part of $E$. Choose $t\in(1/4,3/4)$, a regular value of $n|G-a|^2$ and
of its restriction to $\partial E$, such that $F=E\cap\{h<t\}$ satisfies
\begin{equation}\label{tr:cutcost}
 m(E\setminus F)\le C\varepsilon,\qquad
 P(F;E)/\omega_n\le C\sqrt n\,\varepsilon .
\end{equation}
This follows from Lemma~\ref{tr:osc}, coarea and Sard's theorem,
since $h$ is smooth at these levels. Thus $\partial F$ is piecewise
smooth, with an inherited part $\partial^*F\cap\partial E$ and a new
part $\partial^*F\cap E$. We have
$F\subset B_{1+1/\sqrt n}(a)$. On the inherited part
we have $\nu_F=\nu_E$ and $|x-a-T_\tau|^2\le h/n$.
Consequently, by \eqref{tr:energy} and Lemma~\ref{tr:osc},
\[
 \int_{\partial^*F\cap\partial E}|\nu_F-(x-a)|^2\,dS
 \le C\varepsilon .
\]
From now on we write $\theta$ for $\theta_a$. Since
$|\nu_F-\theta|\le2|\nu_F-(x-a)|$, Cauchy--Schwarz on the inherited
part and \eqref{tr:cutcost} with $\varepsilon\le\sqrt\varepsilon$ on
the new part yield
\begin{equation}\label{tr:normal}
 \int_{\partial^*F}|\nu_F-\theta|\,dS\le C\sqrt{n\varepsilon}.
\end{equation}

\subsection{From normals to volume}

Translate $a$ to zero and write
\[
 \ell(\theta)=\int_0^\infty \mathbf 1_F(r\theta)\,n r^{n-1}\,dr,
 \qquad \int_{\mathbb S^{n-1}}\ell\,d\sigma=m(F).
\]
Let $|D_{\mathbb S}\ell|_\sigma(\mathbb S^{n-1})$ be the total variation
of $\ell$ with respect to $\sigma$, that is, the supremum of
$\int\ell\,\operatorname{div}_{\mathbb S}X\,d\sigma$ over the smooth
tangent fields $X$ on $\mathbb S^{n-1}$ with $|X|\le1$. For such $X$,
the Lipschitz field $x\mapsto|x|X(x/|x|)$ has Euclidean divergence
$(\operatorname{div}_{\mathbb S}X)(x/|x|)$.
Gauss--Green on $F$ therefore gives
\[
 |D_{\mathbb S}\ell|_\sigma(\mathbb S^{n-1})
 \le\int_{\partial^*F}|x|\,|\nu_F-(\nu_F\cdot\theta)\theta|\,dS
 \le C\sqrt{n\varepsilon}.
\]
The spherical $L^1$ Poincar\'e inequality has constant $C/\sqrt n$.
For completeness, take independent standard Gaussian vectors $\xi,\eta$
and let $Z_s=\xi\cos s+\eta\sin s$. For a smooth angular function $g$,
differentiate $g(Z_s/|Z_s|)$ from $0$ to $\pi/2$.
Since $Z_s$ and $Z'_s$ are independent standard Gaussians, this gives
\[
 \int\left|g-\int g\,d\sigma\right|d\sigma
 \le \frac\pi2\sqrt{\frac2\pi}\,\mathbb E|\xi|^{-1}
       \int|\nabla_{\mathbb S}g|\,d\sigma .
\]
Here $\mathbb E|\xi|^{-1}\le C/\sqrt n$ for $n\ge2$ by the Gaussian
radial density. Smooth approximation gives the $BV$ version.
Combining with \eqref{tr:cutcost}, we obtain
\begin{equation}\label{tr:angular}
 \int|\ell-1|\,d\sigma\le C\sqrt\varepsilon .
\end{equation}

We use an elementary fact. If $I\subset(0,\infty)$ is a finite union
of disjoint intervals of total length $\ell$, then $|I\trid(0,1)|$ is
at most $|\ell-1|$ plus twice the sum of the positive left endpoints of
the intervals. Indeed $|I\trid(0,\ell)|=2|(0,\ell)\setminus I|$, and
$(0,\ell)\setminus I$ lies in the gaps before the intervals, each no
longer than the left endpoint of the next interval.
For almost every $\theta$, in the variable $s=r^n$ the section of $F$
along the ray through $\theta$ is such a union, of total length
$\ell(\theta)$, and its positive left endpoints correspond to the points where
the ray enters $F$, where $\nu_F\cdot\theta<0$.
One can first work away from the origin, where almost every ray meets
the piecewise smooth boundary transversely, and then let the inner cutoff
decrease to zero. Integrating over the sphere, the area formula
for radial projection, with Jacobian $|\nu_F\cdot\theta|/r^{n-1}$,
yields
\[
 m(F\mathbin{\triangle} B)
 \le\int|\ell-1|\,d\sigma+
   \frac2n\int_{\partial^*F}|x|\,(\nu_F\cdot\theta)_-\,dS
 \le C\sqrt\varepsilon
\]
by \eqref{tr:normal} and \eqref{tr:angular}. Restoring the translation
and using \eqref{tr:cutcost} yields $\A_a(E)\le C\sqrt\varepsilon$,
with the same center as in \eqref{tiltall}.

\subsection{Numerical bounds and approximation}\label{numerics}
We now track the constants in the preceding estimates.

In \eqref{tr:energy} the three integrals separately admit the bounds
$18\varepsilon$, $2\varepsilon$, $2\varepsilon$. Indeed, for $s>0$ we have
${\min((s-1)^2,|s-1|)}\le8(s-1-\log s)$, by integration of
the derivative on either side of one. Passing from the sum to the
matrix norm costs at most a factor two. The integral of
$\operatorname{div}T_\tau$ in the boundary layer is at most
$D+n\,m(E\setminus E_{-\tau})$, which gives the additional
$2\varepsilon$ for the matrix term.

By Lemma~\ref{tr:cut}, coarea for the two signs gives
$128D+(640/\sqrt n)\int_E |f-b_f|\,|\nabla f|\,dm$ as an upper
bound for $\int_E|f-b_f|^2\,dm$. Thus the three coefficients
in \eqref{tr:var}, after extracting the indicated powers of $n$, may
be taken as $256$, $640^2$ and $2560$. Summing the two variances and
averaging in $\xi$ gives at most
$(512+18\cdot 640^2)\varepsilon\le 8\cdot10^6\varepsilon$,
using $\sin^2+\cos^2=1$ on $H$ and $2\cdot2560\le640^2$ on its
complement. Since $\min(t,1)\le3(1-e^{-t/2})$, the three terms
in Lemma~\ref{tr:osc} are therefore bounded respectively by
\[
 2.5\cdot10^7\varepsilon,\qquad
 2\big(\sqrt{18\cdot2.5\cdot10^7}+18\big)\varepsilon
 \le 5\cdot10^4\varepsilon,\qquad
 2.6\cdot10^7\varepsilon .
\]
The last bound follows from the identity at the end of the proof of
Lemma~\ref{tr:osc}. Coarea gives
$m(E\setminus F)\le10^8\varepsilon$ and
$P(F;E)/\om\le10^5\sqrt n\,\varepsilon$.
On the inherited boundary the integral of $|\nu_F-(x-a)|^2$ is at
most $5.3\cdot10^7\varepsilon$. Its area in units of $\om$ is at
most $1.5n$, so \eqref{tr:normal} holds with
$2\sqrt{1.5\cdot 5.3\cdot10^7}+2\cdot10^5\sqrt\varepsilon\le2\cdot10^4$.

The spherical Poincar\'e constant used above is at most $3/\sqrt n$,
by $\mathbb E|\xi|^{-2}=1/(n-2)$ for $n>2$ and direct integration for
$n=2$. With $|x-a|\le2$ on $F$ and $\varepsilon\le10^{-10}$, the angular and
radial estimates give
\[
 \A_a(E)\le (6+4/\sqrt n)\,2\cdot10^4\sqrt\varepsilon
            +2\cdot10^8\varepsilon\le 2\cdot10^5\sqrt\varepsilon .
\]
By \eqref{tiltall} we also have
$\beta_a(E)^2/\om\le8\varepsilon+5.2\cdot10^7 n\varepsilon$.
The sum in \eqref{joint} is thus at most $10^{12}\varepsilon$.
Taking the infimum over centers and letting $\tau\downarrow0$ gives
the desired bound for the infimum.

For completeness, the identity of \cite[(3.1)--(3.2)]{FJ} before
minimization is
\begin{equation}\label{potential}
 \beta_y(E)^2=P(E)-(n-1)\int_E |x-y|^{-1}\,dx,\qquad |E|=\om .
\end{equation}
The integral on the right is the potential of $E$ at $y$.
The identity follows by applying Gauss--Green to $\theta_y$ with cutoffs at
$y$ and at infinity. The cutoff errors vanish since $n\ge2$ and $E$
has finite measure. When $D\ge10^{-10}$ we can now use any center,
since $\A_y^2+\beta_y^2/(n\om)\le5+D/n\le10^{12}D$.

Approximate a set of finite perimeter strictly in $BV$ by bounded
smooth sets, as in \cite[(2.23)]{FMP}, and dilate them to restore
the volume. The dilations tend to the identity and preserve convergence
of volumes, symmetric differences and perimeters. The terms in
\eqref{joint} converge uniformly in $y$. For the potential this follows
by integrating $|x-y|^{-1}$ over a ball centered at $y$ with volume
equal to that of the symmetric difference, giving a bound
$C_n|E_j\trid E|^{1-1/n}$. This proves \eqref{joint} with an infimum.
The potential and the overlap with $y+B$ are continuous in $y$ and
vanish at infinity, by translation continuity in $L^1$ and approximation
by bounded sets. Thus the sum in \eqref{joint} is continuous in $y$ and,
as $|y|\to\infty$, it tends to $4+P(E)/(n\om)$, which exceeds its value
at any $y$ because the potential is strictly positive. Hence the infimum
of the sum is attained. Scaling gives the result for every volume.
This proves \eqref{joint} and hence \eqref{global}; the optimality of
the order in $n$ is shown in Section~\ref{sharp}.

In particular, for $r_E=1$ the square of the combined asymmetry in
\cite[Theorem 1.1]{FJ} is at most $(4n/c)\,(P(E)-P(B))$, and the order
in $n$ is optimal. Indeed, this square is bounded by
$2\om^2\A_y^2+4\beta_y^2$ at the center above, and $\om\le2n$.
The lower bound follows from the oscillation term alone.

\section{Concentration at every enlargement radius}\label{bm}

\begin{corollary}\label{bmcor}
Let $E$ be measurable with $|E|=\om$. For every $r>0$,
\begin{equation}\label{conc}
 |E+rB|-|(1+r)B|\ge
 \frac{c}{16}\,r(1+r)^{n-2}|B|\,\A(E)^2 .
\end{equation}
For every $0<t<1$,
\begin{equation}\label{bmineq}
 \left(\frac{|(1-t)E+tB|}{\om}\right)^{1/n}-1
 \ \ge\ \frac{c}{16n}\,t(1-t)\A(E)^2.
\end{equation}
Here $c$ is the constant of Theorem~\ref{main}, or any constant
$0<c\le1$ for which $n\delta\ge c\A^2$. Both conclusions hold for every
representative of $E$, on which the two Minkowski sums depend.
\end{corollary}

\begin{proof}
We use the union argument of Barchiesi and Julin \cite[Lemma 4]{BJ}
as in \cite{Cube}. Put $r=t/(1-t)$, $E_s=E+sB$ for $s>0$,
$a_s=m(E_s)^{1/n}$, $H_s=a_s-1-s$, $A_s=\A(E_s)$ and $A=\A(E)$.
We may assume $m(E_r)<\infty$. Brunn--Minkowski implies that $H_s$ is
nonnegative and nondecreasing. At almost every $s\in(0,r)$,
\[
 H'_s\ge \delta(E_s)\ge c A_s^2/n .
\]
Indeed, for each compactly supported smooth vector field $X$ with
$\|X\|_\infty<1$, the map $x\mapsto x+\lambda X(x)$ takes $E_s$
into $E_{s+\lambda}$ for every $\lambda>0$. At a point of differentiability of the
volume, taking the supremum of the first variations gives the perimeter
bound and in particular finiteness of the perimeter.

For each $z$ the enlargement of $E\cup(z+B)$ is contained in
$E_s\cup(z+a_s B)$. Using Brunn--Minkowski on the left and minimizing
the right side over $z$ gives
\[
 a_s(1+A_s/2)^{1/n}\ge 1+s+b,\qquad
 b=(1+A/2)^{1/n}-1 .
\]
Thus $A_s\ge 2n(b-H_s)/a_s$ by concavity. We have
$nb/(1+b)\ge A/(2+A)\ge A/4$, by the geometric sum formula.
If $H_r\ge b/2$, then $H_r\ge A^2/(16n)$. Otherwise
$A_s\ge A/[4(1+s)]$ for $0<s<r$. Integration gives
the following inequality, which also holds in the first case,
\[
 H_r\ge \frac{cA^2}{16n}\,\frac r{1+r}.
\]
Here we used $H_r\ge\int_0^r H_s'\,ds$, valid by monotonicity even
if the growth has a jump at $s=0$. Division by $1+r$ proves
\eqref{bmineq}. Finally,
$(1+r+H_r)^n-(1+r)^n\ge n(1+r)^{n-1}H_r$, giving \eqref{conc}.
\end{proof}

Since $r(1+r)^{n-2}\ge\max\{r,r^{n-1}\}$, \eqref{conc} gives
\cite[Theorem 2]{BJ} for the ball with the absolute constant $c/16$.
At the level of relative volume the same estimate reads
\[
 \frac{|E+rB|}{|(1+r)B|}-1
 \ge\frac{c}{16}\,\frac{r}{(1+r)^2}\,\A(E)^2
 \ge\frac{c}{64}\min\{r,1/r\}\,\A(E)^2 .
\]
This gives a dimension-independent constant in
\cite[Theorem 1.1]{FMM}. For general $E$ of finite positive volume one
replaces $r$ on the right by $r/r_E$ and the comparison ball on the
left by $(r_E+r)B$.

\section{Sharpness of the dimensional orders}\label{sharp}

\subsection{Separated components}
Take $q=2^{-1/n}$ and let $E_L$ consist of two balls of radius
$q$ at mutual center distance $L>4$. A unit ball meets at most one
component and can contain it. Hence $\A(E_L)=1$ and
$n\delta(E_L)=n(2^{1/n}-1)\to\log 2$ as $n\to\infty$.
For the oscillation, at every $y$ one component has center at distance
at least $L/2$ from $y$, so its contribution to the potential
in \eqref{potential} is at most $\om/(L-2q)$. For the other component
the maximum is attained at its center by radial rearrangement.
Evaluating there provides the reverse bound. Since
$(n-1)\int_{qB}|x|^{-1}\,dx=P(qB)$, it follows at fixed $n$ that
\[
 \lim_{L\to\infty}\frac{\beta(E_L)^2}{P(E_L)-P(B)}
 =\frac{2^{1/n}}{2(2^{1/n}-1)}
 \sim\frac{n}{2\log 2}\quad(n\to\infty).
\]
In particular no uniform improvement of the power of $n$ in the
oscillation estimate is possible.

\subsection{Ellipsoids}
We compute the leading coefficient for the deformation used in
\cite[Remark 1.3]{FMM}.
Let $E_\varepsilon=\operatorname{diag}(e^\varepsilon,e^{-\varepsilon},1,\ldots,1)B$
and $u(\theta)=\theta_1^2-\theta_2^2$. The centered comparison ball
maximizes intersection volume by symmetry and Brunn--Minkowski applied
to opposite translates of the intersection. Indeed the intersection at the origin contains the Minkowski average
of the intersections at $z$ and $-z$, which have equal volume. The radial
function of the ellipsoid is $1+\varepsilon u+O_n(\varepsilon^2)$,
so radial integration gives
\[
 \A(E_\varepsilon)=n|\varepsilon|\int|u|\,d\sigma+O_n(\varepsilon^2),
 \qquad \int|u|\,d\sigma=\frac4{\pi n},\qquad
 \int u^2\,d\sigma=\frac4{n(n+2)} .
\]
For the moments, condition on $\theta_1^2+\theta_2^2$ and average over
the uniform angle in the first two coordinates. The first two moments
of $\theta_1^2+\theta_2^2$ are $2/n$ and $8/(n(n+2))$, by rotational
invariance. The support function is $1+\varepsilon u+\varepsilon^2 w+O_n(\varepsilon^3)$
in $C^2$. For a support function $1+s u$ with $\int u=0$, the second
derivative at zero of the normalized volume radius is
$\int ((n-1)u^2-|\nabla u|^2)\,d\sigma$. Indeed the first derivative
of normalized volume is $n\int u\det(\nabla^2 h+hI)\,d\sigma$
along $h=1+s u$, by normal velocity and the inverse Gauss map.
Differentiating the determinant at $s=0$ gives
$\Delta u+(n-1)u$, where derivatives are spherical.
Since $-\Delta u=2n u$, volume preservation gives
$\int w\,d\sigma=(n+1)\int u^2\,d\sigma/2$. Replacing the perturbation
by $1-t$ times itself yields, for each fixed $0<t<1$,
\[
 \lim_{\varepsilon\to0}
 \frac{m((1-t)E_\varepsilon+tB)^{1/n}-1}{t(1-t)\A(E_\varepsilon)^2}
 =\frac{\pi^2(n+1)}{8n(n+2)} .
\]
Since $m((1-t)E_\varepsilon+tB)=|E_\varepsilon+rB|/|(1+r)B|$ and
$t(1-t)=r/(1+r)^2$ for $r=t/(1-t)$, multiplying this limit by $n$ shows
that the relative volume excess $|E_\varepsilon+rB|/|(1+r)B|-1$,
divided by $r(1+r)^{-2}\A(E_\varepsilon)^2$, tends to
$\pi^2(n+1)/(8(n+2))$. This value tends to $\pi^2/8$ as
$n\to\infty$. The same limit as in the display holds for
$\delta(E_\varepsilon)/\A(E_\varepsilon)^2$
because
\[
 \left.\frac{d}{dt}\right|_{t=0}
 m((1-t)E_\varepsilon+tB)^{1/n}
 =\frac{P(E_\varepsilon)}{n\om}-1.
\]
Indeed factor out $1-t$ and differentiate the volume of the parallel
set at radius zero. The expansion above can be differentiated in
$t$ by joint smoothness of the support functions and the volume
formula. This proves the sharp dimensional orders for Fraenkel asymmetry and
concentration even among convex sets.

\section*{Acknowledgements}
This work was supported in part by a grant of access to OpenAI models
through the \mbox{ChatGPT} for Academic Researchers program.

\enlargethispage{\baselineskip}

\end{document}